\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor,tikz}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{
 pdftitle={Linear inequalities in tree densities},
 pdfauthor={Mack Grenfell},
 pdfsubject={Developed and written with OpenAI Codex under Mack Grenfell's direction. No human mathematical review or peer review.},
 pdfkeywords={homomorphism densities, trees, convex cones, undecidability},
 linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-14pt plus -3pt minus -2pt}%
 {6pt plus 1pt}{\large\bfseries\color{coal}}}
\makeatother
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\topic}[1]{\par\medskip\noindent{\color{coal}\bfseries #1.}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\Q}{\mathbb Q}

\newcommand{\err}{\mathcal E}
\newcommand{\eps}{\varepsilon}
\newcommand{\TT}{\mathcal T}
\newcommand{\one}{\mathbf 1}

\newcommand{\norm}[1]{\lVert#1\rVert}
\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\ri}{ri}
\DeclareMathOperator{\cl}{cl}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Linear inequalities in tree densities\par}
\vspace{9pt}
{\large Mack Grenfell\hfill{\normalsize 31 December 2026}\par}
\vspace{12pt}
\small\textbf{Abstract.}
Fix a finite list of trees and ask which linear combinations of their
homomorphism densities are nonnegative on every finite graph. For trees
of equal size and diameter at most three, a univariate polynomial test
decides the question. At diameter four, one fixed list suffices for a
co-r.e.-complete problem. More generally, in each output dimension a
fixed list realizes every computably enumerable system of rational
homogeneous linear inequalities by a linear substitution in the
coefficients. Bipartite hosts suffice throughout. The construction
reads integers from ratios of neighbouring degrees. A change of measure
along edges controls the cost of errors even when the integers are
unbounded.\par
\endgroup

\section{What can a fixed list of trees express?}
All graphs are finite, simple and undirected. A host $G$ has at least one
vertex. Write $t(T,G)=\hom(T,G)/|V(G)|^{|V(T)|}$ for the probability
that a uniform random map from $V(T)$ to $V(G)$ preserves edges. For
a list $\TT$ write $t_\TT(G)=(t(T,G))_{T\in\TT}$. We use $\cone$ for
finite nonnegative real combinations, including zero, and $\ri$ for
relative interior. A set is computably enumerable (c.e.) if some
program lists it, with repetitions and arbitrary delays allowed.

\begin{theorem}\label{main}
For each $r\ge1$ there is an effective finite list $\TT$ of trees
with the same number of edges and diameter at most four such that,
as $A$ varies over rational matrices with $r$ rows and $|\TT|$ columns,
the cones
\begin{equation}\label{closed}
 \cl\cone\{A\,t_\TT(G):G\text{ a host}\}
\end{equation}
are precisely $C=\cl\cone D$ for c.e.\ sets $D\subseteq\Q^r$.
Given an enumerator of $D$ and $\dim C$, one can compute $A$ so that
\begin{equation}\label{finite}
 \cone\{A\,t_\TT(G):G\text{ a host}\}=\{0\}\cup\ri C .
\end{equation}
Every rational nonzero vector in $\ri C$ then lies on the ray of
a single host. All assertions hold simultaneously for all hosts and
for bipartite hosts, and for counts in place of densities.
\end{theorem}

In particular, for any c.e.\ $D$ we can compute $A$ from the enumerator
alone so that for every $\lambda\in\R^r$
\begin{equation}\label{weights}
 \lambda^{\mathsf T} A\,t_\TT(G)\ge0\ \text{for all }G
 \quad\Longleftrightarrow\quad
 \lambda\ge0\ \text{and }\lambda\cdot v\ge0\ \text{for all }v\in D .
\end{equation}
Indeed, add the coordinate vectors to $D$ before applying
Theorem~\ref{main}. Conversely, listing hosts enumerates the rational
constraints of any such test. The fixed trees depend only on $r$.
No practical size bound is intended.

\section{The diameter threshold and related results}\label{scope}
\begin{corollary}\label{halting}
There are three fixed integral linear combinations $F_0,F_1,F_2$
of densities of equal-size trees of diameter at most four for which
deciding, on input $n\ge1$, whether
\[
                  F_0(G)+nF_1(G)+n^2F_2(G)\ge0
                  \quad\text{for every }G
\]
is co-r.e.-complete under computable many-one reductions. The result
persists for bipartite hosts and for counts.
\end{corollary}
\begin{proof}
Take a c.e.-complete halting set $H$ of positive indices. In
\eqref{weights} enumerate $(4m^2-1,-8m,4)$ for $m\in H$. Its pairing
with $(1,n,n^2)$ is $4(m-n)^2-1$, negative exactly when $m=n$.
Clear a common positive denominator in $A$. A failing host is a
finite certificate that can be found by enumeration.
\end{proof}

\begin{proposition}\label{small}
For rational linear combinations of densities of trees with a common
edge count and diameter at most three, validity is decidable. Complete
bipartite graphs detect every failure.
\end{proposition}
\begin{proof}
The case of zero edges is constant. Otherwise write each tree as an edge
with $i,j$ leaves attached to its two ends. With $d(x)=\deg_G(x)/|V(G)|$,
the combination is the average over uniform ordered vertex pairs of
\[
      \one_{xy\in E(G)} f(d(x),d(y)),
\]
where $f$ is the same combination of
$(X^iY^j+X^jY^i)/2$. Homogeneity reduces the test to $f(z,1)\ge0$
for $z>0$, decidable by real root isolation. If negativity occurs,
it occurs at a positive rational $a/b$, and $K_{a,b}$ gives a negative
average by symmetry and homogeneity.
\end{proof}

\topic{Comparison with other problems}
Hatami and Norine \cite[Theorem 2.12]{hn} proved undecidability of
linear density inequalities for unrestricted input graphs.
For two trees of the same positive size the comparison
$t(T,G)\ge t(U,G)$ is decidable. The denominators cancel, and
Kopparty and Rossman's linear program \cite[Theorem 3.3]{kr} computes
the homomorphism domination exponent since trees are chordal and
series-parallel. The three $F_i$ in Corollary~\ref{halting} are sums,
with no bound of three on the number of trees.

Chen \cite[Theorem 3]{queries} obtains undecidability for two varying
connected graphs of equal order and size, diameter two and bounded
tree-depth, and for monomial comparisons on four fixed graphs.
His closed-image theorem \cite[Theorem 1]{images} classifies linear
images after closure for entropy and rank cones. Theorem~\ref{main}
gives the same class of closed cones from ordinary tree densities
by a direct Diophantine construction. We do not require either
of Chen's theorems or assert exact realization of boundary rays.

The bipartite result in \cite{bip} classifies weights in products
of densities by taking logarithms of ratios to a reference density.
There the patterns depend on the enumeration and regular bipartite
hosts detect all failures. Here we vary coefficients of a sum on a
fixed list. In fact if $G$ is regular of normalized degree $d$, every
tree with $E$ edges has density $d^E$, by successively summing over
leaves. Regular hosts could give only one direction here.

\section{Encoding integers without ordering the variables}\label{code}
For most of the proof we include the coordinate vectors in $D$.
Put $C=\cl\cone D$ and
\[
 \Lambda=\{\lambda:\lambda\cdot v\ge0\ (v\in C),\
                         \lambda\cdot\one=1\},
\]
where $\one$ is the vector of ones. Then $\Lambda$ lies in the
probability simplex and represents every nonzero dual ray.
If $\Lambda$ is empty then $C=\R^r$. We never need to compute $\Lambda$.

Clear positive denominators of the listed vectors and enumerate all
positive integer multiples of the results. Denote this new list by $L$.
Write $e(u)$ for the elementary symmetric functions of $u_1,\ldots,u_s$.

\begin{lemma}\label{arith}
There are effective positive integers $s,b$ depending only on $r$
and a computable symmetric vector polynomial $g(u)=h(e(u))$ over
$\Q$, of degree bounded in terms of $r$, with the following properties.
For $u_i$ reciprocals of positive integers,
\begin{equation}\label{margin}
            \lambda\cdot g(u)\ge (u_1\cdots u_s)^b
                       \qquad(\lambda\in\Lambda).
\end{equation}
For each $v\in L$ there are arbitrarily small, pairwise distinct
positive reciprocals $u_i$ at which
$g(u)=(u_1\cdots u_s)^b(\one+c_v v)$ with $c_v\ge1$.
\end{lemma}
\begin{proof}
Apply the Davis--Putnam--Robinson--Matiyasevich theorem \cite{mat}
to the single c.e.\ relation that program $p$ lists a given vector,
using the transformation to $L$ above. We obtain a fixed polynomial
$Q(p,X)$ with integer coefficients whose integer zeros for the given
$p$ project onto $L$ in designated coordinates $v$ of $X$.
Indeed one may encode signed outputs by differences of natural
numbers, impose those differences as equations, replace natural
witnesses by sums of four integer squares and sum squared errors.
Using the universal relation keeps the number of variables and
degrees independent of $p$.

Substitute $n_{3j}-n_{3j-1}-n_{3j-2}$ for each $X_j$, using $m$
variables $n_i$ in all. Add $m$ companions, put $s=2m$, and set
\[
 R=Q^2+\sum_{i=1}^m(n_{m+i}-P_i n_i-1)^2,\qquad P_i=10^{m+i+2}.
\]
For $\sigma$ permuting the $s$ positions, subscript by $\sigma$
to indicate permutation of the arguments. Form the symmetric polynomial
\[
 B(n)=\one+\sum_\sigma
 \big[(1+\norm{v_\sigma}^2) R_\sigma^2\one+v_\sigma\big]
               \prod_{\tau\ne\sigma}R_\tau^2 .
\]
On integer inputs each bracket has nonnegative pairing with $\lambda$.
When $R_\sigma\ne0$ it is coordinatewise positive by integrality,
and otherwise $v_\sigma\in L$.

Fix a witness $X$. For arbitrarily large integers $M$ choose all primary
entries distinct in $[M,4M]$. For each triple choose the two subtracted
entries in $[M,3M/2]$ and determine the third by the equation for
$X_j$. For large $M$ this puts the third in $[M,4M]$. Coincidences
exclude only finitely many lines in a growing square. Set the companions
by their equations. Their intervals $[P_iM+1,4P_iM+1]$ are disjoint.
The ratio of any two companions is below $P_1$, so a pair $b'=P_i a+1$
must start at a primary and end in interval $i$. Its endpoint then
determines its start. Thus exactly one permutation solves all equations,
and $B=\one+c_vv$ with $c_v$ a positive integer.

Finally take $b$ at least one and at least every individual variable
degree in the formal $B$, and set
$g(u)=(\prod_i u_i)^b B(1/u_1,\ldots,1/u_s)$.
The fundamental theorem of symmetric polynomials gives $h$ effectively,
with a degree bound independent of $p$.
\end{proof}

\section{What a tree of radius two can measure}\label{moments}
Work on a finite set with probabilities $\pi_x>0$ and symmetric
weights $0\le W_{xy}\le1$, allowing diagonal entries. The density of
a graph is the expectation of the product of its edge weights under
independent samples from $\pi$. Adjacency matrices with the uniform
law give the original densities. Write
\[
 d_x=\sum_y W_{xy}\pi_y,\qquad
 p_{xy}=W_{xy}\pi_y/d_x,\qquad
 \mu_x=\sum_{y:p_{xy}>0} p_{xy}\,\delta_{d_y/d_x}.
\]
We omit vertices of degree zero from formulas involving ratios.
Let $m_j=m_j(\mu)=\int t^j\,d\mu(t)$, with $m_0=1$. For an integer
$E\ge1$ put $\nu_x=\pi_xd_x^E$ and use $\int f\,d\nu$ for
$\sum_x\nu_x f(x)$.

\begin{lemma}\label{tree}
Give $m_j$ weight $j+1$ for $j\ge1$. If a rational polynomial $F$
in the moments has weighted degree at most $E$, then
$\int F(\mu_x)\,d\nu(x)$ is an effective rational linear combination
of densities of trees with $E$ edges and diameter at most four.
Moreover, for an edge of ratio $t=d_y/d_x$,
\begin{equation}\label{reverse}
                     \nu_y p_{yx}=t^{E-1}\nu_x p_{xy}.
\end{equation}
\end{lemma}
\begin{proof}
For each factor $m_j$ in a monomial use
\[
       d_x^{j+1} m_j(\mu_x)=\sum_y W_{xy}\pi_y d_y^j .
\]
The right side attaches a new neighbour to the root $x$ and $j$ leaves
to that neighbour. Attach the unused powers of $d_x$ as leaves at $x$.
The resulting tree contributes zero at isolated roots, also for the
constant monomial. For \eqref{reverse} use symmetry of
$\pi_xd_x p_{xy}$.
\end{proof}

The two uses of $E$ will be compatible. A high power of $d_x$ clears
the denominators in the moments. It also makes it inexpensive, in
measure $\nu$, to trace an error backwards along edges of increasing
degree. Our aim is to use one vertex to record all the $u_i$ and
a separate path for each $i$ to check that $1/u_i$ is an integer.
Only the local tests, never the lengths of the paths, enter the tree
list.

\section{Recovering the variables from moments}\label{decode}
Put $d_0=1/20$, $R_0=d_0/2$, $H=(4+d_0)/2$ and $N=4s$.
A \emph{data law} has mass $1/N$ in each of the following four slots
for each $u_i\in[0,d_0]$, counting multiplicities:
\begin{equation}\label{slots}
     4+u_i,\qquad d_0-u_i,\qquad
     R_0+\sqrt{u_i/1000},\qquad R_0-\sqrt{u_i/1000}.
\end{equation}
We allow zero here for taking limits. Only strictly positive slots
will be used to build hosts.

The first two slots cancel in every odd moment about $H$. The last
two contribute, before division by $N$, a polynomial in $u_i$ of
degree $j$ to the moment of order $2j+1$. Its leading coefficient is
$2(2j+1)(R_0-H)/1000^j\ne0$. Thus for $j=1,\ldots,s$ the moments
successively recover $\sum_i u_i^j$, starting with $\sum_i 1=s$.
Newton's identities recover $e(u)$. Apply the same rational polynomial
formulas to an arbitrary law and write $z=(z_1,\ldots,z_s)$ for
the result.

Let $P_z$ be the monic polynomial formed by expressing the coefficients of
\[
 \prod_{i=1}^s(t-4-u_i)(t-d_0+u_i)
                   \big((t-R_0)^2-u_i/1000\big)
\]
in elementary symmetric coordinates and substituting $z$. Its $N$
complex roots, counted with multiplicity, have normalized power sums
$\rho_j(z)$, polynomial by Newton's identities. Define
\begin{equation}\label{defect}
 \Delta(\mu)=\sum_{j=1}^{2N}(m_j-\rho_j(z))^2,\qquad
 D_*(a,\mu)=\Delta(\mu)+P_z(a)^2 .
\end{equation}
Both tests vanish for a data law and any of its slots $a$.

\begin{lemma}[Stability]\label{stable}
Let $I=[1/6,1/3]$. There are effective rational $c_0,c_1>0$, an
integer $k\ge1$ and an effective bound $M_0$, depending only on $s$,
with the following properties for every finitely supported probability
law $\mu$ on $[0,\infty)$.
\begin{enumerate}
\item $D_*(a,\mu)\ge c_0$ for $a\in I$.
\item If $0<\eps\le1$ and $\Delta(\mu)\le c_1\eps^k$, then
$m_j\le M_0$ for $j\le2N$, $|z_s|\le1/2$ and some
$u\in[0,d_0]^s$ satisfies
\[
 \norm{z-e(u)}_\infty\le\eps,\qquad
 \mu\{t:|t-4-u_i|\le\eps\}\ge1/(2N)\quad (1\le i\le s).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Consider a sequence with $\Delta\to0$. We first bound the roots of
$P_z$. Otherwise pass to a subsequence on which their maximum modulus
$B$ tends to infinity. Divide the roots and the sampled variable by $B$.
The first moment of the rescaled variable tends to zero since $\rho_1$
is constant. Its $2N$-th moment stays bounded since all rescaled roots
have modulus at most one. Interpolation of moments for a nonnegative
variable now sends moments $1$ through $N$ to zero. The corresponding
root power sums tend to zero by \eqref{defect}. Newton's identities
force the rescaled polynomials to converge to $t^N$, contrary to a
root of modulus one.

It follows that the unscaled moments through $2N$ and hence $z$ are
bounded along the sequence. Pass to limits of these quantities and
of the roots. For any real polynomial of degree at most $2N$, its
average on the limiting roots equals the limit of its expectations.
A nonreal conjugate pair is impossible. Interpolate on the distinct
roots a polynomial of degree below $N$ taking the values $i,-i$
on the pair and zero elsewhere. The polynomial is real by conjugation
and uniqueness, yet its square has negative average. A negative real
root is excluded by testing $t$ times the square of an interpolant
isolating that root.

Take as parameters the roots of the monic polynomial with the limiting
elementary coordinates $z$. The factorization defining $P_z$ holds
over $\mathbb C$. The slots $4+u_i$ force real $u_i$, the last two
slots force $u_i\ge0$, and $d_0-u_i\ge0$. Thus all limiting roots are
as in \eqref{slots}. They avoid $I$, which proves the first bound
by contradiction. We also obtain uniform bounds for the moments and
$|z_s|\le1/2$ at sufficiently small defect since $d_0^s<1/2$.

For fixed $\eps>0$ impose two more requirements:
\begin{enumerate}
\item[(a)] Some $u\in[0,d_0]^s$ approximates $z$ as stated and its
$N$ slots can be matched to the roots of $P_z$ within $\eps/2$.
\item[(b)] For every complex root $w$ of $P_z$, the closed disk
of radius $\eps/2$ about $w$ has $\mu$-mass at least $1/(2N)$.
\end{enumerate}
The preceding subsequence argument gives (a) for small enough
defect. If (b) fails along a sequence with defect tending to zero,
choose one offending root each time. Preserve its disk mass and the
first $2N$ moments by replacing the law by one on at most $2N+2$
atoms. This is Carath\'eodory's theorem applied to the moment
coordinates and one indicator. The roots are unchanged.

Pass to a subsequence on which the offending roots converge and all
atom weights and positions converge, allowing positions to tend to
infinity. Escaping atoms contribute nothing to moments below $2N$
by the top moment bound. The finite limiting atoms thus form a
probability law. This law is supported on the limiting roots, since
the expectation of the square of the limiting monic polynomial tends
to zero and the summands are nonnegative. Interpolating on the
distinct roots determines each mass as its multiplicity divided by
$N$. The atoms converging to the offending root's limit therefore have
total limiting mass at least $1/N$, a contradiction. Together (a)
and (b) give the claimed interval masses.

For clarity, the uniform power in the assertion is effective. Moment
conditions alone require at most $2N+1$ atoms, and failure of (b)
requires at most $2N+2$ as above. All tests on these finite tuples
are first-order over the reals. Split complex roots into real and
imaginary parts and encode the multiset by equality of polynomial
coefficients. The disk indicator takes values zero or one according
to a polynomial inequality. Real quantifier elimination \cite{tarski}
therefore lets us find rational fixed bounds by search. It also
expresses existence of a failure of (a) or (b) with $\Delta\le y$
by finitely many polynomial sign tests in $(\eps,y)$.

In each nonzero test polynomial take the coefficient of the lowest
power of $y$ present. For all sufficiently small $\eps>0$ its absolute
value is at least a positive constant times a power of $\eps$, and
the other coefficients remain bounded. Hence for sufficiently large
$k$ and sufficiently small $c_1>0$ all signs on $0<y\le c_1\eps^k$
agree with their signs for $y$ tending to zero from above at that
$\eps$. Failure there was excluded for each fixed tolerance. Larger
tolerances up to one follow by monotonicity after decreasing $c_1$.
Searching for an integer $k$ and rational $c_1$ by the same decision
procedure terminates.
\end{proof}

\section{Local tests along a path}\label{walk}
At $x$ reached from $y$, call $a=d_y/d_x$ the incoming ratio. A
fresh neighbour has ratio $t$ with law $\mu_x$. We want a move with
\[
           a=\frac1{4+1/n},\qquad t=4+\frac1{n-1}\qquad(n\ge2).
\]
The denominators are related by the polynomial equation $q(a,t)=0$,
where
\[
 q(a,t)=(5a-1)(t-4)-(1-4a),\qquad
 \phi(t)=(t-7/2)(11/2-t).
\]
Define three further tests, writing $\mu$ for the law at the current
vertex:
\begin{align*}
 S(a,\mu)&=\left(\int\phi(t)\,d\mu(t)\right)^2+
       \int(t-a)^2 q(a,t)^2q(t,a)^2\,d\mu(t),\\
 T(a)&=(5a-1)^2,\\
 U(a,\mu)&=(m_1-2)^2+(a-1)^2\big(a-(m_2-m_1)\big)^2 .
\end{align*}
For the desired move give the two ratios probabilities making the
mean of $\phi$ zero. This is possible since $\phi(a)<0<\phi(t)$.
The factor $q(t,a)$ lets $S$ vanish also for arrival from the other
direction. At the end of the path $T$ vanishes for the sole ratio $1/5$.
For a law on $1,z'$ with $z'>2$ and mean two, $m_2-m_1=z'$,
so $U$ vanishes at both ratios. Such vertices will receive the three
small slots of each quartet.

Define two nonnegative polynomials in the moments by
\begin{equation}\label{cost}
 \begin{split}
 P(\mu)&=\int D_*(a,\mu) S(a,\mu)T(a)U(a,\mu)\,d\mu(a),\\
 V(\mu)&=\big(\det [m_{i+j}]_{0\le i,j\le2}\big)^2 .
 \end{split}
\end{equation}
Write $\err=\int P(\mu_x)\,d\nu(x)$. The matrix in $V$ is the Gram
matrix of $1,t,t^2$ in $L^2(\mu)$. Thus $V>0$ exactly when at least
three distinct ratios occur. We will multiply the output by $V$ and
test $\Delta$ separately wherever we read it. The product in $P$
alone need not force a single choice of model at a vertex.

\topic{Paths with small errors}
Fix $0<\eta\le1/100$ and let $J=[13/4,23/4]$. Consider states $(x,a)$
with $a\in I$ in the support of $\mu_x$, with mass
$\omega(x,a)=\nu_x\mu_x(\{a\})$. A state is terminal if
$|5a-1|\le\eta$. Among other states call it good if
$S(a,\mu_x)\le\eta^2/100$, and bad otherwise. From a good state allow
a step to $(y,1/t)$ when $p_{xy}>0$, $t=d_y/d_x\in J$ and
$|q(a,t)|\le\eta$. Then $1/t\in I$.

\begin{lemma}\label{propagate}
If $8\cdot3^{1-E}\le1/2$, the set $B$ of states from which no allowed
path reaches a terminal, including paths of length zero, satisfies
\[
               \omega(B)\le 2 C_1\eta^{-4}\err
\]
for an effective constant $C_1$ depending only on $s$.
\end{lemma}
\begin{proof}
For $a\in I$, $D_*\ge c_0$ by Lemma~\ref{stable} and $U\ge1/16$.
Indeed if $|m_1-2|<1/4$ then $m_2-m_1\ge m_1(m_1-1)\ge21/16$.
Thus the bad states have mass at most $C_1\eta^{-4}\err$ with
$C_1=1600/c_0$.

At a good state $\phi\le1$ everywhere and $\phi\le-9/16$ outside $J$,
so $|\int\phi\,d\mu_x|\le\eta/10$ forces $\mu_x(J)\ge1/4$.
On $I\times J$ both $|t-a|$ and $|q(t,a)|$ are at least one.
The integral in $S$ excludes at most $1/100$ of the mass there
for violating $|q(a,t)|\le\eta$. The allowed moves therefore have
probability at least $1/8$.

Every allowed move from a good state in $B$ leads back into $B$.
Sum their probabilities against $\omega$. At a given $x$ the incoming
probabilities sum to at most one, even if many incoming states use
the same outgoing edge. Consequently
\[
 \tfrac18\omega(B\cap\{\text{good}\})
 \le\sum_{\substack{x,y:\,p_{xy}>0,\ t=d_y/d_x\in J\\ (y,1/t)\in B}}
              \nu_xp_{xy}
 \le 3^{1-E}\omega(B)
\]
by \eqref{reverse}. Adding the bad mass and absorbing proves the claim.
\end{proof}

\begin{lemma}[Reading an integer]\label{integer}
Let $0<\delta\le1/2$, $\delta/2\le u\le d_0$ and
$0<\eta\le\delta^2/1000$. Suppose an edge of ratio $4+v_0$ with
$|v_0-u|\le\eta$ leads to a state outside $B$. Then
$|u-1/n|\le 5000\eta/\delta^3$ for some positive integer $n$.
\end{lemma}
\begin{proof}
Follow an allowed path to a terminal. Degrees strictly increase on each
step, so even the underlying directed graph of moves has no cycle.
Write $a=1/(4+v)$ at each state and $4+v'$ for the next ratio. Then
\[
              |(1-v)v'-v|=(4+v)|q(a,4+v')|\le6\eta .
\]
Initially $v_0\ge\delta/4$. At a move with $v\ge\delta/4$ one has
$v<1$, since $v'\ge-3/4$ would otherwise make the left side at least
one. Thus $v'\ge v-6\eta\ge v/2$ and
\[
       |1/v'-1/v+1|\le 6\eta/(vv')\le200\eta/\delta^2 .
\]
In particular the reciprocal decreases by at least $1/2$, proving
inductively that $v$ never decreases and that there are at most
$8/\delta$ moves. The last value satisfies $|1-v|\le6\eta$ by the
terminal test, giving $|1/v-1|\le12\eta$. If there are $n-1$ moves,
telescoping bounds $|1/v_0-n|$ by $1600\eta/\delta^3+12\eta$.
Multiply by $v_0/n\le1$ and include the initial error.
\end{proof}

\section{One polynomial for all path lengths}\label{sum}
Choose $h,b$ as in Lemma~\ref{arith} and $k,c_1$ as in
Lemma~\ref{stable}. Put
\[
     A_0=sb+5,\qquad \ell>\max(4A_0,kA_0)\ \text{even},\qquad
     Y=z_s^\ell h(z).
\]
For rational constants $K,K'>0$ to be chosen, define the vector
\begin{equation}\label{stat}
 F=K\err\one+
     \int V\big[K'\Delta(1+\norm{Y}^2)\one+Y\big]\,d\nu .
\end{equation}
All local quantities here use $\mu_x$. We fix $E$ large enough for
Lemma~\ref{propagate} and the weighted degrees of the moment polynomials
in \eqref{stat}. By Lemma~\ref{tree}, $F=A\,t_\TT$ for the list of all
trees of size $E$ and diameter at most four, up to isomorphism. We
can take degree bounds before specializing the program parameter or
any scalar constants, so $E$ and the list depend only on $r$.

\begin{lemma}\label{upper}
One can compute $K,K'$ so that $F\in C$ on every finite weighted
host and $F\ne0$ implies $F\in\operatorname{int} C$.
\end{lemma}
\begin{proof}
Fix $\lambda\in\Lambda$. The constants below are uniform in $\lambda$.
If $\Delta\ge c_1$ take $K'\ge1/c_1$ to cover any negative pairing
with $Y$, since $|\lambda\cdot Y|\le\norm{Y}$. When $\Delta<c_1$,
Lemma~\ref{stable} bounds $|z_s|$ by $1/2$ and supplies effective
bounds on all moments needed for $V,z$. Take a rational $M\ge1$
bounding $V$ and $\norm{h(z)}_\infty$ there. If $z_s=0$ there is
no contribution from $Y$. Otherwise split this region into bands
\[
 \delta<|z_s|\le2\delta,\qquad \delta=2^{-j},\quad j\ge1,
 \qquad \eta=c\delta^{A_0}.
\]
Here $c>0$ is a sufficiently small rational. We give its requirements
below. If $\Delta>c_1\eta^k$, it suffices to take
$K'c_1 c^k\ge M2^\ell$, since $\ell>kA_0$.

In the remaining region $\Delta\le c_1\eta^k$ apply
Lemma~\ref{stable} at tolerance $\eta$. Take $c\le1/1000$.
We have $\prod_i u_i\ge\delta-\eta\ge\delta/2$ and hence every
$u_i\ge\delta/2$. For each $i$ an outgoing mass of at least $1/(2N)$
has ratios within $\eta$ of $4+u_i$, all in $J$.

Suppose that for each $i$ at least one such edge reverses to a state
outside $B$. Lemma~\ref{integer} gives reciprocals $w_i$ with
$\norm{u-w}_\infty\le5000\eta/\delta^3$. They need not be distinct.
Choose $c$ small enough that $5000\eta/\delta^3\le\delta/4$. Then
$w_i\ge\delta/4$, and \eqref{margin} gives
$\lambda\cdot h(e(w))\ge(\delta/4)^{sb}$. On $[0,1]^s$ for $u,w$
and a box containing $z,e(u),e(w)$, bound the first derivatives of
$e,h$ by summing absolute monomial bounds. This gives an effective
$L_0\ge1$ such that
\[
 \norm{h(z)-h(e(w))}_\infty\le L_0(\eta+5000\eta/\delta^3).
\]
Requiring $5001 L_0 c\le 4^{-sb}/2$ makes this at most half the
margin in every band. Thus $\lambda\cdot h(z)>0$.

It follows that at any vertex in this region with negative pairing,
at least $1/(2N)$ of its outgoing probability goes along edges in $J$
whose reversals belong to $B$. This conclusion uses just one failed
interval, so overlapping intervals cause no loss. By \eqref{reverse}
and Lemma~\ref{propagate} the $\nu$-mass of these vertices is at most
$2N3^{1-E}\omega(B)\le4NC_1\eta^{-4}\err$. The total negative
contribution is therefore bounded in magnitude by
\[
     4NC_1 M^2 2^\ell c^{-4}\err
                   \sum_{j\ge1}2^{-j(\ell-4A_0)} .
\]
Take $K$ larger than the rational coefficient of $\err$ in this bound.
All choices use only the supplied polynomials and fixed constants.
Duality for closed convex cones now gives $F\in C$.

For strictness, increase both $K,K'$ by one. This adds a positive
multiple of $\one$ whenever $\err>0$ or $\int V\Delta\,d\nu>0$,
putting $F$ in the interior since $C$ contains the orthant. Otherwise
every state of positive mass avoids $B$ for each tolerance, and
$\Delta=0$ wherever $V>0$ on the nonisolated part. The strict margin
above applies at every such vertex with $z_s\ne0$. If there is none
then $F=0$. Otherwise every nonzero dual functional is strictly
positive on $F$, which suffices by the supporting hyperplane theorem.
When $\Lambda$ is empty the conclusion is automatic.
\end{proof}

\section{Building hosts for the listed vectors}\label{hosts}
For $v\in L$ choose the tuple in Lemma~\ref{arith} with
$u_i=1/n_i$ and $n_i>40$. We prescribe a finite weighted host by
degree ratios and transition probabilities. Give one vertex $x$ the
data law, using a separate neighbour for each slot and probability
$1/N$ per neighbour. For each large slot continue along a path with
successive forward ratios
\[
                 4+1/n_i,\quad 4+1/(n_i-1),\quad\ldots,\quad 5.
\]
At intermediate vertices balance $\phi$ as in Section~\ref{walk},
and at the endpoint move back with probability one. Each other slot
has ratio $r'\in(0,1/2)$. Its neighbour moves back with probability
$1/(z'-1)$, where $z'=1/r'>2$, and otherwise stays put. This gives
the law of mean two used in $U$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[line width=.85pt] (0,0)--(2.35,0)--(5.05,0)--(5.65,0);
\draw[line width=.85pt,densely dotted] (5.65,0)--(6.95,0);
\draw[line width=.85pt] (6.95,0)--(7.55,0)--(9.55,0)--(11.55,0);
\foreach \x in {2.35,5.05,7.55,9.55}
  \fill (\x,0) circle (2.25pt);
\draw[line width=.8pt,fill=white] (11.55,0) circle (3pt);
\fill (0,0) circle (3pt);
\node[above=3pt] at (0,0) {$x$};
\node[above=3pt] at (1.175,0) {$4+1/n$};
\node[above=3pt] at (3.70,0) {$4+1/(n-1)$};
\node[above=3pt] at (8.55,0) {$4+1/2$};
\node[above=3pt] at (10.55,0) {$5$};
\foreach \x/\lab in {2.35/n,5.05/{n-1},7.55/3,9.55/2,11.55/1}
  \node[below=3pt] at (\x,0) {$\lab$};
\foreach \x in {-0.75,0,0.75}{
 \draw[line width=.5pt] (0,0)--(\x,-1.06);
 \fill (\x,-1.06) circle (1.9pt);
 \draw[line width=.5pt] (\x,-1.06) .. controls +(-.47,-.62) and +(.47,-.62) .. (\x,-1.06);
}
\node[right,anchor=west,font=\small] at (1.08,-1.27)
 {Three small slots\quad $\cdot$\quad return to $x$ or stay};
\node[anchor=east,font=\small] at (11.95,-1.27) {Terminal};
\draw[thin] (11.55,-.69)--(11.55,-.97);
\end{tikzpicture}
\caption{One quartet at the data vertex. Above the path are forward
degree ratios. Below each vertex is the reciprocal of the preceding
ratio minus four, computed as $1/(t-4)$. Loops represent diagonal
weights before passage to a simple bipartite host.}
\label{fig:path}
\end{figure}

Ignoring loops, the support is a tree. Assign relative degrees $d_x$
recursively along its edges, then assign positive masses recursively
by $\pi_x d_xp_{xy}=\pi_y d_yp_{yx}$ and normalize their sum to one.
Scale all degrees by a common positive constant small enough that
$W_{xy}=d_xp_{xy}/\pi_y\le1$. This matrix is symmetric, has exactly
the assigned degrees, and realizes the prescribed walk.

Every arrival makes one of the factors of $P$ vanish. Away from $x$
at most two ratios occur, so $V=0$. At $x$ at least three distinct
ratios occur, $\Delta=0$, and $z_s=\prod_i u_i>0$. Hence \eqref{stat}
equals a strictly positive multiple of $\one+c_v v$.

\begin{lemma}\label{lift}
For a finite weighted host with rational masses and weights there is
a finite simple bipartite graph $G$ satisfying
$t(T,G)=2^{-|E(T)|}t(T,W)$ for every tree $T$.
\end{lemma}
\begin{proof}
Take two sides of size $m$ each. On each side put $m\pi_x$ vertices
of type $x$. Split each type into $q$ equal classes, where $q$ is a
common denominator for the weights and $m$ clears all the needed
denominators. Between type $x$ on the left and type $y$ on the right,
join classes completely if the right index minus the left index
modulo $q$ belongs to $\{0,\ldots,qW_{xy}-1\}$, empty for weight
zero. From either side every vertex of type $x$ has exactly
$m\pi_yW_{xy}$ neighbours of type $y$. Hence a uniform new vertex
has probability $\pi_y W_{xy}/2$ of being such a neighbour.
Root $T$ arbitrarily and expose children after parents. For each
type assignment this gives one factor $1/2$ per edge in addition
to its weighted density contribution. Sum over assignments.
\end{proof}

Approximate the masses and symmetric weights by rationals in their
respective simplex and cube. Tree densities are polynomials in this
finite data. Lemma~\ref{lift} and the common edge count therefore put
the weighted output in the closed cone of bipartite outputs. For each
cleared generator $v$ we included every $jv$, $j\ge1$, in $L$.
The cone thus contains $\one/(j c_{jv})+v$ for every $j$, and by
closure contains $v$. This proves \eqref{closed} in the case where
$D$ includes the coordinate vectors, by Lemma~\ref{upper}.

\section{Closure, rational rays and effectiveness}\label{finish}
\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Still in the case with the coordinate vectors, let $S$ be the finite
conic hull of bipartite outputs. We have $\cl S=C$ and all nonzero
outputs on arbitrary hosts are interior by Lemma~\ref{upper}.
For any interior point, place a small full-dimensional simplex in
$C$ with that point strictly inside. Approximate the vertices by
points of $S$. Small perturbations preserve strict containment, so
the point belongs to $S$. Adding a point of $C$ to an interior
point stays in the interior, giving \eqref{finite} for both host classes.

For general $D$, let $k'=\dim C$. If $k'=0$ take the zero map.
Otherwise wait for $k'$ independent listed vectors and put them in
the columns of $B$. They span $C$ linearly. Take a rational left
inverse $J_B$ and enumerate $(J_B v,0)\in\Q^r$ for $v\in D$, padding
with $r-k'$ zeros. Add all $r$ coordinate vectors. The resulting
closed cone is
\[
        \{a\in\R^{k'}:Ba\in C\}\ \times\ \R_{\ge0}^{\,r-k'} .
\]
Indeed the first $k'$ coordinate vectors were already represented
and $B$ is an isomorphism onto the span. Apply the construction in
dimension $r$ and postcompose with $(a,b')\mapsto Ba$. This maps the
interior onto $\ri C$ and proves both cone identities with the very
same tree list. Conversely any rational matrix yields a c.e.\ list
of rational outputs by enumerating finite hosts.

All trees have $E+1$ vertices, so passing to counts rescales each
vector by $|V(G)|^{E+1}$. For a rational nonzero point of $\ri C$,
\eqref{finite} writes it as a nonnegative real combination of finitely
many rational bipartite count vectors after applying $A$. The
coefficients may be chosen rational, by solving the rational linear
system on the positive support and approximating its free parameters.
Clear denominators and take that many disjoint copies of each host.
Counts add because every pattern is connected. This gives the claimed
single bipartite host on the ray.
\end{proof}

\topic{Why the dimension matters}
There is no uniform procedure from an arbitrary enumerator alone for
\eqref{closed}. For distinct trees in our list, the density functions
are linearly independent. To see this, use hosts on $E+1$ labelled
vertices and represent counts as multilinear polynomials in Boolean
edge variables, reducing powers by idempotence. The monomial of a
labelled spanning copy of a given tree can arise only from a
surjection onto all vertices, hence from an isomorphism. Its
coefficient is positive for that tree and zero for every other.
Multilinear polynomials are determined on the Boolean cube, proving
independence. Even restricting hosts to bipartite graphs preserves
independence by Lemma~\ref{lift}. Thus the zero cone forces $A=0$.
An enumerator printing a single nonzero vector only upon halting
would turn a uniform procedure into a halting test. This is the
same obstruction as for the full-span source cones in \cite{images}.

\medskip\noindent{\small\textbf{Provenance and checks.}
This paper was developed and written with OpenAI Codex under Mack
Grenfell's direction. The idea of a reciprocal countdown along
increasing degrees arose in earlier work within the same project.
The accompanying exact computations test finite instances of the
identities used here. They do not verify the general proof. There has
been no human mathematical review or peer review.}
\end{document}